\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\zz}{\mathbb Z}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Zp}{\mathbb Z_p}

\title[Legendre products and elliptic traces]{Prime-power blocks of Legendre products and the elliptic trace of a reciprocal double octic}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\begin{document}
\begin{abstract}
At smooth reduction we prove a three-term congruence modulo $p^{2r}$ for every consecutive aligned block of $p^r$ weighted products of four Legendre polynomials. At good primes the trace comes from a quartic elliptic curve, including supersingular reduction. We prove a two-term law at every singular reduction and a rule for deleting parameters congruent to either sign of one. The recurrence coefficients can be transported throughout a residue class. We prove a triangular transfer of congruences for arbitrary sequences. Applied to products of any length, it gives a recurrence without a unit hypothesis and a formula for the first residue on every trivalent tree. At every finite formal height we recover the minimal formal recurrence from the blocks to any precision. A logarithm on a product of projective lines identifies the Frobenius equation for three and four factors. For arbitrary lengths
at least four and all nondegenerate entries we recover the slope
below one factor on the residual complete intersection. For normalized
reciprocal pairs without transversal collisions this is the entire
factor of slopes below one on the smaller twisted summand.
\end{abstract}
\maketitle
\section{The block problem}
Write $P_n(1)=1$ for the usual normalization. For a prime $p>2$, $x=(x_1,\ldots,x_d)\in\Zp^d$ and integers $r,k\ge0$ put
\[
 S_N=\sum_{n=0}^{N-1}(2n+1)\prod_{i=1}^d P_n(x_i),\quad
 B_N=S_N/N\quad(N>0),\qquad
 W_r(k)=S_{(k+1)p^r}-S_{kp^r}.
\]
Thus $S_0=0$. Set $W_{-1}(k)=0$ for every $k$. Write $D(u,v,t)=u^2+v^2+t^2-2uvt-1$,
$D_{ij}(t)=D(x_i,x_j,t)$, and let $\chi$ be the quadratic character modulo $p$.
\begin{introtheorem}\label{main}
For $d=4$ assume that $D_{12}D_{34}$ is separable modulo $p$. Let $E$ be the smooth completion of
$y^2=D_{12}(t)D_{34}(t)$, with either point at infinity as origin. Write
\[
 a=p+1-\#E(\F_p)=-1-\sum_{t\in\F_p}\chi(D_{12}(t)D_{34}(t)).
\]
For every $r\ge1$ and every $k\ge0$ one has
\[
 W_r(k)-paW_{r-1}(k)+p^3W_{r-2}(k)\equiv0\pmod{p^{2r}}.
\]
For $d=3$ assume $p\nmid D(x_1,x_2,x_3)$. Then
$W_r(k)\equiv p\chi(D(x_1,x_2,x_3))W_{r-1}(k)\pmod{p^{2r}}$.
\end{introtheorem}
In the notation of the reciprocal construction \cite{rec,chain}, put $2x_i=h_i+h_i^{-1}$ over a splitting field and $v=2t$. Its quadratic kernel becomes $Q(2u,2v,2w)=4D(u,v,w)$. In four rows this changes the product by $16$ and gives precisely $E$. The block proof below is independent of the Hodge decomposition or any claim about its algebraic realization.

\begin{introtheorem}\label{all}
For every $d\ge1$, $B_N\in\Zp$. Take $r\ge1$ and $k\ge0$. There are explicit $g_j\in p^{j-1}\Zp$, independent of $r,k$, such that
\[
 W_r(k)\equiv\sum_{j=1}^r p^j g_j W_{r-j}(k)\pmod{p^{2r}},\qquad g_1\equiv B_p\pmod p .
\]
If $B_p$ is a unit this simplifies to $W_r(k)\equiv p\alpha W_{r-1}(k)\pmod{p^{2r}}$ with a fixed unit $\alpha$. If $p\mid B_p$, then $p^{r+\lceil r/2\rceil}\mid W_r(k)$.
\end{introtheorem}
\begin{introtheorem}\label{tree}
Let $d\ge3$. Take any unrooted trivalent tree with leaf variables $x_i$ and one indeterminate $t_e$ for each internal edge. Put $h=(p-1)/2$. At each internal vertex use the three incident variables as arguments of $D$. Then
\[
 B_p\equiv\left[\prod_e t_e^{p-1}\right]\prod_{\nu}D_\nu^h\pmod p.
\]
\end{introtheorem}
For a path of internal vertices this is the middle coefficient of the chain in \cite{chain}. Tree independence is asserted for this residue. Birational equivalence of all tree models is a separate question.

\begin{introtheorem}[All reductions and deletion of factors]\label{singular}
The three-factor statement of Theorem~\ref{main} holds also when
$p\mid D(x_1,x_2,x_3)$, with $\chi(0)=0$.
For four factors suppose $Q=D_{12}D_{34}$ has a repeated root
over $\overline{\F}_p$. There is a unique
$\epsilon\in\{-1,0,1\}$ with
\[
 \epsilon\equiv-1-\sum_{t\in\F_p}\chi(Q(t))\pmod p .
\]
For $r\ge1$ and $k\ge0$ one has
\[
 W_r(k)\equiv p\epsilon W_{r-1}(k)\pmod {p^{2r}} .
\]
More generally, for any $d\ge1$ with at most four entries
satisfying $x_i^2\not\equiv1\bmod p$, use the following rule
to determine the recurrence. Append exact ones if $d<3$.
While there are more than three entries and some $x_i\equiv\pm1$,
make such an entry congruent to $1$ by changing two signs if
needed and delete it. Use the three- or four-factor coefficients
above or in Theorem~\ref{main} on the resulting tuple, keeping
the original $W_r(k)$ throughout.
\end{introtheorem}

Only the reduction of the discarded parameters is prescribed.
In particular the rule applies to $p$-adic perturbations of the
values $1,-1$ at arbitrary height.

\section{Prior work and dependencies}
Baranov \cite{Bar} evaluated an infinite weighted product of four Legendre polynomials by an elliptic integral. We study the finite arithmetic blocks. The Legendre addition theorem \cite{dlmf} and the classical Christoffel--Darboux identity are the analytic inputs. Weighted divisibility for multivariable Schmidt polynomials \cite{sch} already gives related integrality statements. The odd moments in \cite{odd} concern boundary formulae and bilinear arithmetic. The stationary digit method \cite{sta} treats a different family of factorial ratios at double Hasse roots. The total-degree result \cite{tot} compares two truncation quotients via a chosen Frobenius lift. Integral reduction of polynomial weights in the cubic Fricke setting requires tracking boundary denominators \cite{Fri}. Here we fix the arguments and vary the consecutive block. Our arithmetic input is the congruence mechanism of Mellit and Vlasenko \cite{mv} and the formal-group method of Stienstra and Vlasenko \cite{sti,vl}. We give the needed digit argument, compute the coordinate on the product of projective lines and transfer the recurrence to a different sequence. In particular a proof of the three-term law does not follow from knowledge of the first Hasse coefficient.
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (0,0) {Addition formula\\\cite{dlmf}};
\node[base] (b) at (5,0) {Matrix product and\\triangular coefficients};
\node[main] (c) at (10,0) {Tree formula\\Theorem~\ref{tree}};
\node[ext] (d) at (0,-2) {Digit expansions\\\cite{mv}};
\node[base] (e) at (5,-2) {Transfer lemma};
\node[main] (f) at (10,-2) {All lengths\\Theorem~\ref{all}};
\node[ext] (g) at (0,-4) {Formal logarithms\\\cite{sti,vl}};
\node[base] (i) at (5,-4) {Residual intersection\\and formal units};
\node[main] (j) at (10,-4) {Smooth and singular laws\\Theorems~\ref{main} and~\ref{singular}};
\foreach \u/\v in {a/b,b/c,b/e,d/e,e/f,g/i,i/j,e/j} \draw[arr] (\u)--(\v);
\end{tikzpicture}
\end{center}
\section{One Laurent polynomial for any number of factors}
For an invertible matrix $L$ define $X(L)=(L_{11}L_{22}+L_{12}L_{21})/\det L$. Set
\[
 M_i=\begin{pmatrix}1&(x_i-1)/2\\1&(x_i+1)/2\end{pmatrix},
 \quad Z_i=\operatorname{diag}(z_i,1),\quad
 M=M_1 Z_1 M_2\cdots Z_{d-1} M_d .
\]
We have $X(M_i)=x_i$ and $\det M_i=1$. Put
\[
 Y=\frac{1-X(M)}2=-\frac{M_{12}M_{21}}{z_1\cdots z_{d-1}},\qquad A_j=\CT Y^{j-1}.
\]
Each entry is multiaffine. Thus every exponent of $Y$ lies in $[-1,1]^{d-1}$.
\begin{lemma}\label{addition}
For all $n\ge0$, $\CT P_n(X(M))=\prod_i P_n(x_i)$.
\end{lemma}
\begin{proof}
Write $U=X(L),V=X(R)$. Multiplication gives
\[
 X(L\operatorname{diag}(z,1)R)=UV+az+b/z,\qquad
 a=\frac{2L_{11}L_{21}R_{11}R_{12}}{\det L\det R},
\quad b=\frac{2L_{12}L_{22}R_{21}R_{22}}{\det L\det R}.
\]
Hence $4ab=(U^2-1)(V^2-1)$. For a polynomial test function the constant term depends only on $UV,ab$, since equal numbers of $az$ and $b/z$ must be chosen. For $-1<U,V<1$ choose $a=b=\sqrt{(1-U^2)(1-V^2)}/2$. The constant term is the angular average on the circle. The zero Fourier mode in the addition theorem is $P_n(U)P_n(V)$. The two sides are polynomial in $U,V$ and therefore agree identically. Repetition over the separating variables proves the assertion, also when $a$ or $b$ vanishes.
\end{proof}
\begin{lemma}\label{tri}
One has $B_N=\sum_{j=1}^N c_{N,j} A_j$ with
\[
 c_{N,j}=\frac Nj\prod_{i=1}^{j-1}(1-N^2/i^2)
 =(-1)^{j-1}\frac Nj\binom{N-1}{j-1}\binom{N+j-1}{j-1}.
\]
For $v=v_p$ these numbers satisfy
\begin{align}
 v(c_{N,j})&\ge\max(0,v(N)-v(j)),\label{val}\\
 c_{N,pj}&\equiv c_{N/p,j}\pmod {p^{2v(N)}}\quad(p\mid N,\ pj\le N).\label{lift}
\end{align}
\end{lemma}
\begin{proof}
Subtract $(2n+1)P_n(X)$ in the three-term recurrence and telescope to get
$(X-1)\sum_{n<N}(2n+1)P_n(X)=N(P_N(X)-P_{N-1}(X))$.
Apply Lemma~\ref{addition}. Before taking the constant term the divided expression at $X=1-2Y$ is
\[
 \frac{P_{N-1}(1-2Y)-P_N(1-2Y)}{2Y}.
\]
In $P_N(1-2Y)$ the coefficient of $Y^j$ is $(-1)^j\binom Nj\binom{N+j}j$. The corresponding unsigned coefficient for $N-1$ is $(N-j)/(N+j)$ times this unsigned coefficient. Subtraction and division by $2$ give the displayed $c_{N,j}$. This proves integrality at odd primes. The binomial formula gives the other bound in \eqref{val}. In the product for $c_{N,pj}$, factors with $p\mid i$ together with $N/(pj)$ give $c_{N/p,j}$. Every remaining factor belongs to $1+p^{2v(N)}\Zp$, giving \eqref{lift}.
\end{proof}

\section{A transfer principle}
\begin{proposition}\label{transfer}
Let $(A_j)_{j\ge1}$ be any integral $p$-adic sequence and define $B_N$ by Lemma~\ref{tri}. Suppose $b_0=1$ and $b_l\in p^{l-1}\Zp$ for $l>0$. If for every $m,s\ge1$,
\[
 \sum_{l=0}^s b_l A_{mp^{s-l}}\equiv0\pmod{p^s},
\]
the same holds for $B$. In particular differences of the endpoints $NB_N$ on aligned blocks obey the recurrence with coefficients $p^l b_l$ modulo $p^{2s}$.
\end{proposition}
\begin{proof}
Put $N=mp^s$. Expand the desired sum for $B$ and replace the inner summation index $i$ by $j=p^l i$. The coefficient of $A_{j/p^l}$ in this part of the sum is $b_l c_{N/p^l,j/p^l}$. When $1\le l\le t=\min(s,v(j))$, $l$ applications of \eqref{lift} replace it with $b_l c_{N,j}$ with error of valuation at least
$(l-1)+2(s-l+1)\ge s$.
Thus the whole sum reduces to
\[
 \sum_{j=1}^N c_{N,j}\sum_{l=0}^{t} b_l A_{j/p^l}.
\]
The inner sum is divisible by $p^t$ by the hypothesis with $m'=j/p^t$ (trivial for $t=0$). Equation~\eqref{val} supplies $p^{s-t}$. Multiply the result by $mp^s$ and subtract the versions with $m=k+1$ and $m=k$, using zero as the endpoint for $k=0$.
\end{proof}
In fact this argument works for any triangular array with \eqref{val} and \eqref{lift}. It implies no converse by triangular inversion, since the diagonal coefficients need not be units.

\section{A recurrence without smoothness}
We prove Theorem~\ref{all} for any Laurent polynomial $Y$ over $\Zp$ supported in $[-1,1]^s$, with the transform of Lemma~\ref{tri}. Write $H=Y^{p-1}$ and
\[
 R_0(P)=P,\qquad R_i(P)=P(z)^{p^i}-P(z^p)^{p^{i-1}}\quad(i>0).
\]
Here $z^p$ means simultaneous substitution. The binomial theorem first gives $p\mid R_1(P)$ and then $p^i\mid R_i(P)$, by raising two congruent elements to the $p$-th power. Exponents in $R_i(P)$ belong to $p^i$ times the Newton polytope of $P$.
For $A_{mp^s}$ expand
\[
 Y^{mp^s-1}=\prod_{j=0}^s P_j^{p^j},\qquad P_j=H\ (j<s),\quad P_s=Y^{m-1},\qquad
 P_j^{p^j}=\sum_{u=0}^{j}R_u(P_j)(z^{p^{j-u}}).
\]
A choice $u_j$ in every slot has valuation at least $\sum_j u_j$. Call $l\in\{1,\ldots,s\}$ a cut if $j-u_j\ge l$ for every $j\ge l$. Each slot prevents at most $u_j$ cuts, namely $j-u_j<l\le j$. Choices admitting no cut vanish modulo $p^s$.

For the first cut $l$, exponents in the first $l$ slots have absolute values at most $(p-1)\sum_{j<l}p^j=p^l-1$ in each coordinate. Exponents in the remaining slots are divisible by $p^l$. The constant term therefore factors. After removing the common substitution $z\mapsto z^{p^l}$ the suffix is unrestricted. The prefix is precisely a choice on $l$ slots all equal to $H$ with no internal cut, since suffix slots cannot prevent an earlier cut. Define $g_l$ as the sum of the constant terms over these prefixes. At least $l-1$ potential cuts must be prevented, so $g_l\in p^{l-1}\Zp$. We have proved
\[
 A_{mp^s}\equiv\sum_{l=1}^s g_l A_{mp^{s-l}}\pmod{p^s}.
\]
Apply Proposition~\ref{transfer} with $b_l=-g_l$ for $l\ge1$. Moreover $g_1=A_p$ and $B_1=1$.

If $g_1$ is a unit the map $u\mapsto\sum_{l\ge1}g_l u^{1-l}$ on units is a strict contraction since the first summand is constant and all subsequent summands contain $p$. Let $\alpha$ be its unique fixed point. Suppose the one-step recurrence for $B$ holds at levels below $s$. For $2\le l\le s$ it gives
$B_{mp^{s-1}}\equiv\alpha^{l-1}B_{mp^{s-l}}\pmod {p^{s-l+1}}$.
Multiplication by $g_l$ gives enough precision. The tail $l>s$ vanishes modulo $p^s$. The recurrence becomes $B_{mp^s}\equiv\alpha B_{mp^{s-1}}$, as required, with the same formula at $s=1$. If $p\mid g_1$, induction instead gives $v(B_{mp^s})\ge\lceil s/2\rceil$. For $l=1$ one gains one, and for $l\ge2$ one gains $l-1\ge l/2$. Passage to endpoints proves Theorem~\ref{all}.

\begin{corollary}
The same transfer from $A$ to $B$ and the recurrence of
Theorem~\ref{all} hold for $Y$ supported in any lattice polytope
$\Delta$ whose only relative interior lattice point is zero.
Here $B$ is the triangular transform, with endpoints $NB_N$.
\end{corollary}
\begin{proof}
The prefix exponents lie in $(p^l-1)\Delta$. If a prefix exponent
is in $p^l\zz^s$, its quotient by $p^l$ belongs to
$(1-p^{-l})\Delta$, a subset of the relative interior, and so
must be zero. This replaces the only cube bound in the digit proof.
The geometric hypothesis is the one used in \cite{mv}.
\end{proof}
\section{Contraction on a trivalent tree}
The valuation bound \eqref{val} at $1\le j<p$ and the lift
\eqref{lift} at $j=p$ give $B_p\equiv A_p\bmod p$.
All these identities are polynomial in the parameters since the
only determinant denominator in $X(M)$ is a monomial. In fact $B_p$ as a polynomial in a single leaf has degree at most $p-1$, by its defining sum and integral coefficients from Lemma~\ref{tri}. For any $F$ of degree at most $p-1$ we have
\begin{equation}\label{edge}
 \CT_z F(UV+az+b/z)=[w^{p-1}]\,D(U,V,w)^h F(w)\quad\text{in }\F_p,
\end{equation}
where $4ab=(U^2-1)(V^2-1)$. To see this, take the constant term of $(w-UV-az-b/z)^{-1}$ at infinity. The geometric expansion gives
$\sum_{j\ge0}\binom{2j}{j}(ab)^j/(w-UV)^{2j+1}=D(U,V,w)^{-1/2}$ with leading term $w^{-1}$. In characteristic $p$ this last expression equals
$D^h w^{-p}(1+O(w^{-p}))$.
Extract $[w^{-1}]$ after multiplication by $F$. The error has degree at most $-2$, proving \eqref{edge}.

For two arguments $U,V$, use $A_p$ and $2^{p-1}=1$ to get
\[
 B_p(U,V)\equiv\CT_z(1-UV-az-b/z)^{p-1}
 =((1-UV)^2-4ab)^h=(U-V)^{p-1}.
\]
The middle equality follows by comparing coefficients of $(ab)^j$ using $\binom{p-1}{2j}\binom{2j}j\equiv(-4)^j\binom hj$. Combine two leaves using Lemma~\ref{addition} in the defining
sum for $B_p$ over $\mathbb Q_p$. Reduce the resulting integral
polynomial identity modulo $p$ and then apply \eqref{edge}.
This order avoids reducing a sum divided by $p$ term by term. For three leaves the last contraction is
$[w^{p-1}]D(U,V,w)^h(w-x_3)^{p-1}=D(U,V,x_3)^h$
because $(w-x)^{p-1}=\sum_{i=0}^{p-1}w^{p-1-i}x^i$ in $\F_p$. Every larger trivalent tree contains two leaves meeting at a vertex. Replace them by one leaf with variable $w$ and apply induction. The coefficient extractions in distinct variables commute. This proves Theorem~\ref{tree}.
\subsection{Affine traces, all trees and all extension degrees}
Put $q=p^f$, $m=d-3$ and let $\mathcal T$ be any tree of
Theorem~\ref{tree}. For leaf values in $\F_p$ define
\[
 \Sigma_q(\mathcal T)=\sum_{(t_e)\in\F_q^m}
 \chi_q\left(\prod_\nu D_\nu\right),\qquad\chi_q(0)=0.
\]
\begin{corollary}\label{treecount}
For any leaf values in $\F_p$, including degenerate values,
\[
 (-1)^m\Sigma_q(\mathcal T)\equiv B_p^f+m\pmod p.
\]
\end{corollary}
\begin{proof}
Write $P=\prod_\nu D_\nu^h$. The summand in $\F_q$ equals
$\prod_{a=0}^{f-1} P((t_e^{p^a})_e)$ since the leaves lie in $\F_p$.
Its degree in each edge variable is at most $2(q-1)$.
The sum of a monomial over the affine field is zero unless its
degree is a positive multiple of $q-1$, when the sum is $-1$.
To obtain degree $q-1$ the first exponent from $P$ must be $p-1$,
the only such choice in $[0,2(p-1)]$ modulo $p$. Subtract and divide
by $p$ repeatedly. Thus the coefficient with all degrees $q-1$
is $B_p^f$ modulo $p$.

If one edge has degree $2(q-1)$, both incident vertices must use
the leading term in that variable, with coefficient one. They can
contribute no other variables. Each next edge must obtain at least
$q-1$ from its other end, forcing the leading term there too.
Propagation on both sides gives exactly one choice of coefficient
one with all remaining edges of degree $q-1$. No second edge
can have double degree. This proves the correction $m$.
\end{proof}
For the split regular chain of \cite{chain}, rescale variables by two.
Each kernel acquires the square factor $4$, so the affine sum there is
$\Sigma_q$ when the normalized leaves lie in $\F_p$.
In five and six rows the resolved cover count minus the base count is
respectively $\Sigma_q-2$ and $\Sigma_q+3$ modulo $p$ by the boundary
calculation of \cite{chain}. On its good arithmetic open, the trace
on negative middle cohomology of the resolved chain is therefore
$B_p^f$ modulo $p$ in both cases, including the cohomological sign.
The residue does not determine the full characteristic polynomial.

\paragraph{Independent checks.}
The script \texttt{tree\_check.py} uses that the negative projective
sum of a binary form of degree $2(p-1)$ extracts the middle coefficient,
since infinity cancels the highest power. It tests 3,360 contractions
for $3\le d\le12$ and higher block ratios or nonunit bounds in 180
further examples. The affine version has a separate check in
\texttt{tree\_affine.py}.

\section{A logarithm and the residual intersection}\label{log}
Let $s=d-1\ge2$, $R=\Zp$, $T=(\PP^1_R)^s$. Homogenize
$-M_{12},M_{21}$ separately to sections $f,g$ of
$\mathcal O(1,\ldots,1)$. Set $\mathcal I=\mathcal O(-2,\ldots,-2)$,
$H=fg\in H^0(T,\mathcal I^\vee)$ and $Z=\prod_i z_i$.
In the torus frame $Y=H/Z$. We allow $H$ to vanish identically
on the closed fibre. This is useful at parameters congruent
to $1$ or $-1$.

For a nilpotent commutative $R$-algebra $J$ without unit,
give $\mathcal I\otimes_R J$ the abelian group law
\[
 u*v=u+v+Huv.
\]
Here multiplication by $H$ contracts one line-bundle factor.
The inverse is $-u/(1+Hu)$. Denote the resulting Zariski sheaf
by $\mathcal V_H(J)$. Its filtration by powers of $J$ has additive
factors $\mathcal I\otimes_R(J^i/J^{i+1})$. For a scheme $V$
over a field $K$ and a nilpotent $K$-algebra $J$ use
$\mathcal U_V(J)=1+\mathcal O_V\otimes_K J$ with ordinary
multiplication.

\begin{proposition}\label{logprop}
For all parameters $G(J)=H^s(T,\mathcal V_H(J))$ is a
one-dimensional formal group with a coordinate whose logarithm is
\[
 \mathcal L(t)=\sum_{j\ge1} A_j\,t^j/j .
\]
Its special fibre in this coordinate depends only on the residues
of the parameters. Suppose on the special fibre $f,g$ are
nonzero sections forming a regular sequence at all their common
zeros. Let $C$ be their scheme-theoretic intersection there.
For $J$ over $\F_p$ we then have
\[
 G(J)\cong
 \begin{cases}
 H^{s-2}(C,\mathcal U_C(J)) & s\ge3,\\
 H^0(C,\mathcal U_C(J))/(1+J) & s=2 .
 \end{cases}
\]
\end{proposition}
\begin{proof}
Use the total complex of the two standard charts in each
coordinate, successively applying the two-open Mayer--Vietoris
complexes. Intersections are products of affines with tori.
The sheaves on them are acyclic in positive degrees by the
additive filtration. The top term is on the full torus with
no outgoing differential.
For the additive line bundle $\mathcal I$ the only cohomology is
in degree $s$ with generator $Z^{-1}$. Indeed in one coordinate
the faces kill exponents $\ge0$ and $\le-2$. The tensor product
leaves only $(-1,\ldots,-1)$. The monomial calculation works
with any additive coefficient module.

For $t\in J$ take the class of
$u(t)=tZ^{-1}/(1-tY)$. This parametrization is bijective.
For a square-zero ideal killed by $J$, changing $t$ by $\delta$
in that ideal changes the class by the additive generator times
$\delta$. The long exact sequence has no obstruction or kernel
from adjacent cohomology by the preceding computation and
filtration. Induct through the powers of $J$. Evaluation on
universal truncated polynomial ideals in two variables gives
a power series law over $R$. Over $\mathbb Q_p$ the sheaf logarithm
$\sum_{i\ge1}(-1)^{i-1}H^{i-1}u^i/i$ is additive for $*$,
by the formal logarithm identity with $H$ an indeterminate.
At $u(t)$ it equals
$\sum_{j\ge1}Z^{-1}Y^{j-1}t^j/j$, since $1+Hu(t)=(1-tY)^{-1}$.
This identity holds polynomially in $H$ at each degree.
Taking the coefficient of $Z^{-1}$ proves the logarithm formula.

When $pJ=0$, the sheaf and coordinate are pushforwards from
the special fibre with $H$ reduced modulo $p$. This proves the
assertion about residues. Now work entirely on that fibre,
denoted by $T_0$. In the regular-sequence case set $D'=D_f+D_g$
for the sum of the two effective divisors. Multiplication by
$H$ identifies $\mathcal I$ with its ideal, and $u\mapsto1+Hu$
identifies $\mathcal V_H(J)$ with the kernel of restriction
$\mathcal U_{T_0}(J)\to\mathcal U_{D'}(J)$.

The structure sheaf of $T_0$ has no positive cohomology and
$\mathcal O(-1,\ldots,-1)$ has no cohomology at all, also
with additive coefficients. The divisor sequences give only
constants in degree zero and no higher cohomology for $D_f,D_g$.
The same assertions for formal units follow by filtration.
The restriction sequence from $T_0$ therefore identifies $G(J)$
with $H^{s-1}(D',\mathcal U_{D'}(J))$.
The sequence from $D'$ to $D_f,D_g$ and then $C$ is exact,
with the map from the two components to $C$ given by the quotient
of restrictions. This follows by additive filtration and
$(f)\cap(g)=(fg)$. The long exact sequence gives the two formulas.
\end{proof}

\begin{lemma}\label{drop}
Permutations and simultaneous changes of two signs preserve $G$
in the given coordinate. If $d\ge4$ and $x_d\equiv1\bmod p$,
the special fibre of $G$ in that coordinate is unchanged on
discarding $x_d$.
\end{lemma}
\begin{proof}
The first operations preserve all $B_N$ by parity and symmetry.
Lemma~\ref{tri} then gives equality of the $A_j$ by triangular
inversion over $\mathbb Q_p$, where the diagonal entries are
nonzero. The logarithms agree, hence so do the integral laws.
For the second assertion choose the lift $x_d=1$ by
Proposition~\ref{logprop}. Now $P_n(1)=1$ gives the same
argument with one fewer factor. The change of lift here is
only for the special law. We retain the original logarithm
when lifting a Frobenius equation.
\end{proof}

\section{Elimination and the Frobenius polynomial}
We work on the special fibre with $F$ denoting the $p$-power
Frobenius endomorphism over $\F_p$. Factor $M=L Z_2 R'$ with $L=M_1 Z_1 M_2$ and $R'=M_3$ or $M_3 Z_3 M_4$. The equations for the two off-diagonal entries are homogeneous linear in the two coordinates of $Z_2$. Their determinant is
\[
 L_{11}L_{22}R'_{12}R'_{21}-L_{12}L_{21}R'_{11}R'_{22}
 =\tfrac12\det L\det R'\,(X(R')-X(L)).
\]
The expression on the right denotes polynomial continuation at the boundary. Under the hypotheses of Theorem~\ref{main} we check that the coefficient matrix has rank one everywhere on the determinant locus. Then the unique kernel line is regular on each open with one invertible entry. This proves scheme-theoretic elimination.

\paragraph{Three factors.}
Replacing two $x_i$ by their negatives preserves every product by parity and preserves $D$. By Lemma~\ref{drop} we may ensure $x_1+1$ is a unit before forming the matrices. Since $R'_{11}=R'_{21}=1$, the second row of the system consists of $L_{21},L_{22}$. The first equals $z_1+(x_1+1)/2$. At zero and infinity its homogeneous value is nonzero and elsewhere $L$ is invertible. With $a,b$ from Lemma~\ref{addition} for $M_1,M_2$, the binary equation is
\[
 a z_1^2+(x_1x_2-x_3)z_1+b=0 .
\]
Its discriminant is $D(x_1,x_2,x_3)$, a unit, including the case of a root at infinity. Thus $C$ is quadratic \'etale. Both sections are nonzero on the special fibre because the determinant is nonzero as a polynomial. The intersection has codimension two in the smooth ambient surface, giving the required regular sequence. Proposition~\ref{logprop} gives the completion of the quotient of the restriction of scalars of $\mathbb G_m$ by the diagonal torus. In the split case Frobenius raises the ratio coordinate to $p$. In the nonsplit case it also interchanges the labels and inverts the ratio. In group notation Frobenius $F$ over $\F_p$ satisfies $[p]=[\chi(D)]F$.
\paragraph{Four factors.}
Separability implies that each $x_i^2-1$ is a unit and the two branch pairs are disjoint. Now $X(L)$ and $X(R')$ are degree-two maps on projective lines, each of the form $uv+az+b/z$ with $ab$ a unit. Their branch divisors are $D_{12}$ and $D_{34}$. Each sends $0,\infty$ to infinity without ramification. The determinant equation is their fibre product. At a boundary solution both matrices have all entries nonzero, by their rank-one factorizations. In the torus both are invertible. A zero coefficient matrix would need both off-diagonal entries of $L$ and $R'$ to vanish, or both diagonal pairs to vanish. Indeed each column of $L$ and corresponding row of $R'$ must then be supported on the same single coordinate. In the first case both maps take the value $1$, in the second both take $-1$. In either case the value is ramified on both sides since $X(L)-1=2L_{12}L_{21}/\det L$ and $X(L)+1=2L_{11}L_{22}/\det L$, and likewise for $R'$. This contradicts disjointness.

The fibre product is smooth because at most one cover ramifies at each value. It is geometrically connected because the two quadratic extensions have distinct branch divisors. Four branch values give eight simple ramification points, so $2g(C)-2=-8+8=0$. As above we have the required regular sequence. Multiply the two square roots $2az+uv-t$ from the two quadratic equations, with their respective parameters. This gives a rational map $C\dashrightarrow E$ defined over the
residue field. It extends to a morphism by smoothness of $C$ and
properness of $E$. The two square classes are independent even
over $\overline{\F}_p(t)$ by disjointness of the branch divisors,
so adjoining the product of the square roots gives an intermediate
quadratic extension. The morphism has degree two. In particular $\operatorname{Pic}^0(C)$ is isogenous to $E$ by pullback, since the norm composed with pullback is multiplication by two. It has the same trace $a$. For a smooth proper connected curve, $H^1(C,1+\mathcal O_C\otimes J)$ is its formal Picard group. Indeed on the split thickening restriction on global units is surjective and the kernel on Picard groups is this cohomology group. Thus on the special fibre of $G$ the elliptic Frobenius equation \cite{sil} gives
$[p]-[a]F+F^2=0$.

\subsection{Transport of a full recurrence}
The lift used here also explains which coefficients can be
transported under a change of parameters at arbitrary length.
For $c\in\Zp$, multiplication $[c]_G$ is defined by continuity.
Indeed each coefficient of $\mathcal L^{-1}(c\mathcal L(t))$
is polynomial in $c$ over $\mathbb Q_p$ and integral on integers,
hence on $\Zp$. Its reduction depends only on $c$ and the
special law, by taking coefficientwise limits of integer
multiplications.

\begin{proposition}\label{transport}
Let $d\ge3$ and $b_0=1,\ b_l=p^{l-1}c_l$ with $c_l\in\Zp$
for $l\ge1$. The hypotheses on $A$ in Proposition~\ref{transfer}
are equivalent to the special-fibre endomorphism equation
\[
 [p]+\sum_{l\ge1}[c_l]F^l=0,
\]
where the sum uses the formal group. Thus the same coefficients
work in the block law for any parameter tuple with the same
special formal group in this coordinate.
\end{proposition}
\begin{proof}
In our coordinate the endomorphism $F$ is $t\mapsto t^p$.
Take the integral series
\[
 U=[p]_G(t)+_G\sum_{l\ge1}^{G}[c_l]_G(t^{p^l}),
\]
with coefficientwise finite formal sum. The endomorphism
equation says $U\in p\Zp[[t]]$. This is equivalent to
$\mathcal L(U)\in p\Zp[[t]]$. Indeed the forward direction
uses $j-v_p(j)\ge1$ for $j\ge1$. Conversely, at each degree
the terms $A_jU^j/j$ for $j\ge2$ use only lower coefficients
of $U$, so induction gives the same divisibility.
Additivity yields
\[
 [t^N]\mathcal L(U)=
 \frac pN\left(A_N+\sum_{1\le l\le v_p(N)}
                    b_l A_{N/p^l}\right).
\]
This gives exactly the congruence at $s=v_p(N)$. At $N=mp^s$
with $s<v_p(N)$ the terms $l>s$ vanish modulo $p^s$ by the
bound on $b_l$. This proves the equivalence and the last
assertion follows by Proposition~\ref{transfer}.
\end{proof}

For Theorem~\ref{main} put $(a,e)=(\chi(D),0)$ in the
three-factor case and take the elliptic trace $a$ and $e=1$
in the smooth four-factor case. The equations proved above
give $b_1=-a,b_2=ep,b_l=0$ for $l>2$. This proves
Theorem~\ref{main}.

\begin{corollary}\label{unitlift}
For any length $d\ge3$, compute the $g_l$ of Theorem~\ref{all}
at one lift of the parameters. Those same $g_l$ give valid
block recurrences throughout the residue class. If $B_p$ is
a unit, the fixed point $\alpha$ is constant on that class.
Both assertions persist when extra factors congruent to one
are appended.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{transport} with $b_l=-g_l$ and
Lemma~\ref{drop}. The unit condition is preserved since
$B_p\equiv g_1\bmod p$. The contraction argument gives
the same $\alpha$ for every lift. It is unique since
$B_{p^r}/B_{p^{r-1}}\equiv\alpha\bmod p^r$ for every $r\ge1$,
with unit denominator by induction.
\end{proof}
The corollary transports a valid recurrence. The defining
prefix sums for $g_l$ themselves may vary with the lift.

\section{Degenerate intersections and the two-term law}\label{bad}
We prove Theorem~\ref{singular}. The lifting argument in Proposition~\ref{transport} works whenever the special formal group
has $[p]=[a]F$ with $a\in\{0,1,-1\}$. It then gives the
two-term law with $e=0$, as well as $A_p\equiv a\bmod p$.
All geometry in this section takes place on the special fibre.

\subsection{A double point in three factors}
Suppose $D(x_1,x_2,x_3)=0$ in $\F_p$. If some
$x_i^2\ne1$, place that entry second and arrange $x_1+1\ne0$
by Lemma~\ref{drop}. The quadratic of the preceding section has
leading coefficient $x_2-1\ne0$. The nonzero-row argument still
applies, so the special intersection is scheme-theoretically
the dual-number scheme $\operatorname{Spec}\F_p[\delta]/(\delta^2)$.
In particular the sections intersect properly and the
regular-sequence hypothesis holds. Its formal units modulo
constants form the additive formal group, by
$u\mapsto1+\delta u$. Hence $[p]=0$.

If every $x_i^2=1$, vanishing of $D$ forces the product of
the three residues to be $+1$. Paired sign changes permit
all three lifts to be chosen as $1$ for the special-fibre
calculation. Then $M_{12}=0$ and the law in
Proposition~\ref{logprop} is additive. Again $[p]=0$.
This proves the three-factor assertion. In four factors, if
any $x_i^2=1$ modulo $p$, Lemma~\ref{drop} now gives
$[p]=[a]F$ for some $a=0,1,-1$ by reducing to three factors.

\subsection{Colliding branch pairs in four factors}
It remains to treat $x_i^2\ne1$ for all four residues and
$D_{12}D_{34}$ with a repeated root. We first work over
$\overline{\F}_p$. The two degree-two maps in the elimination
argument have two distinct branch points each and the pairs
share one or two points. Their fibre product $C_0$ is smooth
away from the common branch values. At each common value
it has one ordinary node by the completed local model
$u^2=v^2$ in odd characteristic.

With one common value the square classes are independent
and the normalization of $C_0$ is a connected biquadratic
cover of degree four. The inertia order at each of the
three branch values is two. At the common value both covers
give the same ramified quadratic extension of the completed
local field, since units there are squares. Riemann--Hurwitz
gives $2g-2=-8+6=-2$. Thus $C_0$ is rational with one node.
With two common values the two covers are isomorphic over
the algebraic closure, since the ratio of the radicands
has even divisor on the projective line. The two graphs of
the possible identifications are rational and meet transversely
at both ramification points.

\paragraph{The actual incidence curve.}
The coefficient matrix has rank one on $C_0$ except possibly
at the nodes. Indeed the boundary and the rank-zero tests of
the smooth case show that rank zero requires a common branch
value and either two diagonal or two anti-diagonal matrices
$L,R'$. Over each exceptional point the incidence curve $C$
has a whole projective line. It therefore has dimension one.
The two sections are nonzero by the determinant calculation.
Their common locus has codimension two in a smooth threefold,
so the regular-sequence condition of Proposition~\ref{logprop}
holds.

At a rank-zero point take local parameters $u,v$ in the two
source lines. Each vanishing entry has a simple zero since it
is linear with nonzero leading coefficient. Thus the equations
for the kernel line $[\lambda:\mu]$ have the form
\[
 A v\lambda+B u\mu=0,\qquad C' u\lambda+D' v\mu=0,
\]
with $A,B,C',D'$ local units, after interchanging $u,v$ in
the anti-diagonal case. In the chart $z=\lambda/\mu$ solve
the first equation formally for $u$. The second becomes
$v H(v,z)=0$, where
\[
 H(0,z)=D'(0)-C'(0)A(0)z^2/B(0).
\]
Its two simple nonzero zeros give transverse intersections
with the vertical line, with distinct slopes $u/v$.
The point at infinity in $z$ is smooth by the other chart.
Thus this line subdivides the corresponding edge of the
nodal graph. The result is a connected cycle of rational
components, including the case of a single rational component
with a self-node.

\paragraph{Frobenius on the cycle.}
After a finite splitting extension, the normalization sequence
for formal units gives one copy of $1+J$ per node modulo
changes of trivialization on the rational components. Indeed
at a node the map takes the ratio of the two branch values.
Any prescribed ratio lifts locally by the Chinese remainder
theorem at the two points of the normalization. Moreover $H^1(\PP^1,\mathcal U_{\PP^1}(J))=0$ by filtration.
Taking the product of these ratios along an orientation of
the cycle kills all changes of trivialization. It identifies
the quotient with $1+J$, since the ratios on a spanning
tree can all be set to one successively. The Galois action
on this description preserves or reverses the orientation.
Consequently the $\F_p$-Frobenius in the split coordinate
is the $p$-th power or its inverse. This proves
$[p]=[a]F$ for $a=1$ or $-1$ over $\F_p$.

\subsection{Identification and arbitrary lengths}
In all the singular four-factor cases the lifting argument
and Theorem~\ref{tree} give, for $Q=D_{12}D_{34}$,
\[
 a\equiv A_p\equiv B_p\equiv [t^{p-1}]Q(t)^{(p-1)/2}
 \equiv-1-\sum_{t\in\F_p}\chi(Q(t))\pmod p .
\]
Indeed summing a polynomial of degree $2p-2$ over $\F_p$
picks out the negatives of its coefficients in degrees $p-1$
and $2p-2$. The latter coefficient here is one. Since $p>2$
the three possible representatives are distinct. This proves
the formula for $\epsilon$. For example, if $Q$ is the square
of a monic separable quadratic with $n$ rational roots, the raw
integer character expression is $n-1-p$, whereas $\epsilon=n-1$.

Finally suppose at most four residues have square different
from one. For fewer than three arguments append exact ones
until there are three. This preserves $S_N$ identically.
In larger tuples apply Lemma~\ref{drop} repeatedly, flipping
the sign of a retained entry along with each discarded negative
residue. This yields the indicated Frobenius equation in the
original special group. The original integral law and logarithm
then give the congruence for the original blocks. This concludes
Theorem~\ref{singular}.

\section{A finite recurrence and determination of the height}\label{height}
The first invariant of the blocks is the height of a formal group. It measures exactly how many initial blocks vanish at the strongest precision before the first loss of a digit. The underlying polynomial is classical. Compare the characteristic polynomial and the congruences for logarithm coefficients of Vlasenko \cite{FG}. Here we identify the normalization and the sharp assertion for weighted sums.

\begin{theorem}\label{heightthm}
Take any $d\ge3$, including singular parameters. Let $h$ be the height of the special law of Proposition~\ref{logprop}. For $h$ finite there are coefficients $c_1,\ldots,c_h\in\Zp$ determined by the special law, with $c_h$ a unit and $p\mid c_l$ for $l<h$, such that for all $r\ge1$ and $k\ge0$,
\begin{equation}\label{finite}
 W_r(k)+\sum_{l=1}^{\min(r,h)}p^{2l-1}c_l W_{r-l}(k)
        \equiv0\pmod{p^{2r}} .
\end{equation}
Moreover
\[
 v_p(W_r(k))\ge 2r-\lfloor r/h\rfloor,\qquad
 \frac{W_{jh}(k)}{p^{2jh-j}}\equiv(-c_h)^j W_0(k)\pmod p\quad(j\ge1).
\]
At infinite height every block vanishes modulo $p^{2r}$. The first $r\ge1$ for which $p^{2r}\nmid W_r(0)$ is exactly the height, with the empty minimum equal to infinity. No shorter recurrence of the displayed shape with fixed integral coefficients works for all blocks at finite height.
\end{theorem}
\begin{proof}
Use $F(t)=t^p$ and the special formal group sum. A nonzero endomorphism has initial monomial $at^{p^i}$. Comparing first homogeneous terms in the homomorphism identity gives $(x+y)^n=x^n+y^n$ at the first degree $n$. Writing $n=p^i m$ with $m$ prime to $p$, the coefficient of $x^{p^i}y^{n-p^i}$ rules out $m>1$. If $[p]$ is nonzero, its linear term vanishes and its order is $p^h$ with $h\ge1$.

For $0\le i<h$ and $j\ge0$, $[p^j]F^i$ has order $p^{jh+i}$ by composition. Every possible leading degree occurs exactly once. Starting with $F^h$, cancel its first coefficient by a digit times the corresponding endomorphism, using formal subtraction. This works because the coefficients lie in $\F_p$. Repeat in increasing order, assigning zero to skipped indices. Every degree eventually stabilizes. Collecting terms with the same $i$ gives
\[
 F^h=\sum_{i=0}^{h-1}[a_i]F^i,\qquad
 a_i\in p\Zp,\quad a_0/p\in\Zp^\times .
\]
The first digit used is at $j=1,i=0$. Regrouping uses the coefficientwise continuity of scalar multiplication proved above. Distinct orders $p^{hv_p(a_i)+i}$ give uniqueness by looking at the first nonzero monomial of a putative relation. Multiplying $[a_0]+\cdots+[a_{h-1}]F^{h-1}-F^h=0$ by $p/a_0$ gives the required equation. Proposition~\ref{transport} followed by Proposition~\ref{transfer} multiplies $c_l$ first by $p^{l-1}$ and then by $p^l$. This gives \eqref{finite}. If $[p]=0$ take all coefficients zero.

Induct on $r$. Terms with $l<h$ have valuation at least $2r-\lfloor(r-l)/h\rfloor$. For $l=h$ the bound is $2r-1-\lfloor(r-h)/h\rfloor=2r-\lfloor r/h\rfloor$. At $r=jh$ every shorter term and the modulus have at least one more digit. Dividing and iterating proves the residue formula. Since $W_0(0)=1$, sharpness follows. For a shorter recurrence test $k=0$ successively at $r=1,\ldots,h-1$. Earlier positive-length blocks vanish to precision $2(r-l)$ and inductively their coefficients $c_l$ are multiples of $p$. The term with $l=r$ forces $p\mid c_r$ whenever present. At $r=h$ this would force $W_h(0)$ to vanish to precision $2h$, a contradiction.
\end{proof}

\begin{corollary}[Recovering the entire formal polynomial]\label{recover}
At finite height and for $b\ge1$, the single sequence $W_r(0)\bmod p^{2r}$ through $r=bh$ suffices to recover all $c_l\bmod p^b$ by one linear system. The last index is necessary in general for determining $c_h$ by these congruences.
\end{corollary}
\begin{proof}
Put $j=b-1$. Use the equations with $r=jh+i$, $1\le i\le h$, omitting terms with $l>r$. Divide each by $p^{2r-1-j}$. By Theorem~\ref{heightthm} the right side is integral since $\lfloor r/h\rfloor\le j+1$. The coefficient of $c_l$ has valuation at least
$j-\lfloor(r-l)/h\rfloor$, zero as a lower bound for $l\le i$ and at least one for $l>i$. All diagonal entries are the same unit $W_{jh}(0)/p^{2jh-j}$. The matrix is lower triangular modulo $p$ with invertible determinant. The divided equations are known modulo $p^{j+1}$ and determine the desired solution. Finally varying $c_h$ by $p^{b-1}$ changes no earlier equation since for $h\le r<bh$ we have $\lfloor(r-h)/h\rfloor\le b-2$. This last minimality refers to these linear equations without additional input.
\end{proof}

\paragraph{Example and limitation.}
At $p=7$ with six arguments $(-5,-5,3,3,3,3)$ the first two blocks starting at zero vanish modulo $7^2,7^4$, respectively. The third divided by $7^5$ is $6$ modulo $7$. Thus $h=3$, $c_3\equiv1\bmod 7$ and the two-step law cannot hold. The script \texttt{height.py} uses exact integer recurrence and also records examples of heights one and two. In the elliptic ordinary case the minimal law has length one whereas the smooth curve has a degree-two polynomial. Even exact recovery of this formal polynomial alone leaves the other slopes of a higher-dimensional geometric factor to be determined separately.

\section{The factor of slopes below one}\label{slopes}

We compare three normalizations. The formal equation uses the
endomorphism $t\mapsto t^p$. On Witt cohomology this substitution
will give Verschiebung. The reciprocal polynomial instead uses
crystalline Frobenius. Switching the two would give an incorrect
slope as soon as the height exceeds two.

Let $d\ge4$, $m=d-3$, $k=\F_p$. Assume first only
$x_i^2\ne1$ in $k$. Write $C$ for the projective intersection
in Proposition~\ref{logprop}. Define
\[
 L_G(T)=
 \begin{cases}
  1+\sum_{j=1}^h p^{j-1}c_jT^j& h<\infty,\\
  1& h=\infty ,
 \end{cases}
\]
with the coefficients of Theorem~\ref{heightthm}. All slopes use
$v_p(p)=1$ on the eigenvalues in factors $1-\lambda T$.

\begin{theorem}\label{wittfactor}
The intersection is a complete intersection of dimension $m$.
The polynomial $L_G(T)$ is the entire slope $<1$ factor on
$H^m_{\rm rig}(C/\mathbb Q_p)$, even if $C$ is singular. At
finite height the $h$ eigenvalues have slope $1-1/h$.
For every $a\ge1$ one has
\[
 \#C(\F_{p^a})\equiv 1+(-1)^m\sum_\lambda\lambda^a\pmod{p^a},
\]
where the sum uses just $L_G$. Conversely these congruences for
all $a$ characterize $L_G$ among finite products with slopes $<1$.
\end{theorem}
\begin{proof}
First work on the torus. Separate the last matrix as
$L Z_{d-1} M_d$. Both outside matrices are invertible and all
entries of $M_d$ are nonzero. The two linear equations for the
joining coordinate have at most one common solution. Indeed a
zero coefficient matrix would force $L=0$. The determinant
condition is $X(L)=x_d$, a nontrivial equation by the expansion
in Lemma~\ref{addition}, starting with two factors. Inductively
the preceding $X$ is nonconstant and hence its square differs
generically from one. Every multiaffine coefficient of either
entry $M_{12},M_{21}$ is a product of nonzero matrix entries,
so neither section contains a whole coordinate boundary divisor.
There is thus no common divisor. The two sections give the
Koszul resolution with terms $\mathcal O(-2,\ldots,-2)$,
two copies of $\mathcal O(-1,\ldots,-1)$ and $\mathcal O$.
The middle term is acyclic. The others contribute one copy of
$k$ in degrees $s$ and zero respectively before shifting.
Consequently
\[
 H^i(C,\mathcal O_C)=
 \begin{cases} k&i=0,m,\\0&\text{otherwise}.\end{cases}
\]
In particular the intersection is nonempty.

Write $N_n=H^m(C,W_n\mathcal O_C)$ for cohomology of
$p$-typical Witt vectors of length $n$, and put $N=\lim N_n$.
The successive kernels of truncation are additive structure
sheaves. The same vanishing holds in intermediate and higher
degrees, global sections are $W_n(k)$, and truncation is
surjective on top cohomology. Using the sequence with first
coordinate quotient and kernel $V W_{n-1}\mathcal O_C$ gives
\[
 0\longrightarrow N_{n-1}\xrightarrow{V} N_n
       \longrightarrow k\longrightarrow0 .
\]
For $m=1$ the preceding map on global sections surjects by
constant lifts. Passing to the limit gives injective $V$,
$N/VN=k$, and $N/V^nN=N_n$ by iteration. In particular $N$ is
separated and complete for $V$. The surjective systems have
zero derived inverse limit in degree one, so these computations
also calculate the cohomology of $W\mathcal O_C$.

We spell out how the formal equation acts. In the group of
truncated series $1+t\mathcal O_C[t]/(t^{b+1})$ the map
\[
  (a_i)_{i\ge0}\longmapsto\prod_{p^i\le b}
                     E_p(a_it^{p^i}),\qquad
  E_p(t)=\exp\left(\sum_{j\ge0}t^{p^j}/p^j\right)
\]
is the first direct factor in the Artin--Hasse decomposition.
Indeed $E_p$ is integral at $p$ by the product
$\prod_{p\nmid n}(1-t^n)^{-\mu(n)/n}$, as is seen by taking
logarithms. The coefficients of the logarithm of the displayed
map at $p^j$ are the Witt ghost polynomials divided by $p^j$,
so it is additive for Witt addition by a universal polynomial
identity, first over characteristic zero and then by reduction.
Including the corresponding maps with $t$ replaced by $t^u$
for all $1\le u\le b$ prime to $p$ gives a product isomorphism.
The coefficient of degree $up^i$ recovers the next coordinate
with coefficient one once lower degrees are known. These
isomorphisms commute with truncation.

Taking $H^m$ and passing to the limit therefore realizes $N$ as
a direct factor of the formal curves of $G$, by
Proposition~\ref{logprop}. Substitution $t\mapsto t^p$ acts on
this factor by $V$, inserting a zero initial Witt coordinate.
On formal curves over $k$ it also acts by composition with the
formal endomorphism $F$, since all coefficients are in $\F_p$.
Scalar multiplication by $\Zp$ commutes with these identifications
by truncation. The proof of Theorem~\ref{heightthm} gives
\[
         p+\sum_{j=1}^h c_j V^j=0
\]
on $N$ at finite height, and $pN=0$ otherwise.

For finite $h$, $V^h=pU$ with
$U=-c_h^{-1}(1+\sum_{j<h,\ j\ge1}(c_j/p)V^j)$ invertible
by completeness. Thus $N$ is $p$-torsion free, complete for $p$,
and $N/pN$ has dimension $h$ by its $V$-filtration. Lifting a
basis and taking successive $p$-adic digits proves that $N$ is
free of rank $h$. The displayed polynomial in $V$ is Eisenstein
after division by its leading unit, hence is the characteristic
polynomial up to that unit. Witt Frobenius $\varphi$ satisfies
$\varphi V=p$. Since the ground field is $\F_p$, it is linear.
Consequently
\[
 \det(1-T\varphi\mid N[1/p])
   =\frac{p+\sum_{j=1}^h c_j(pT)^j}{p}=L_G(T).
\]
The eigenvalues of $V$ have valuation $1/h$, proving the slope
claim. At infinite height $N[1/p]=0$.

The comparison of Berthelot, Bloch and Esnault \cite{BBE}
identifies this rational Witt cohomology with the slope $<1$
part of rigid cohomology. It applies to the proper, possibly
singular, intersection. In degree zero there is just one unit
eigenvalue $1$, and in every other degree except $m$ this part
vanishes by the same truncation argument. The rigid trace formula
now gives the congruences. Finally a difference of two power sums
divisible by $p^a$ at index $a$ gives a series convergent on
$|T|_p<p$. As a rational function it is a sum of integral
multiples of $\lambda T/(1-\lambda T)$. Each distinct nonzero
eigenvalue of slope $<1$ would give a pole inside that disc
unless its net multiplicity were zero. This proves uniqueness.
\end{proof}

The point counts give a test independent of the construction of
any smooth resolution. We now relate this factor to the smaller
reciprocal summand. We give an extension-field comparison first and then an
independent geometric argument on a smaller open.

\subsection{An extension-field formula with no spreading restriction}
There is a way to compute the same slopes from a tree without
resolving anything. This also explains why the affine sums must
be corrected even when we only want a congruence.
For $q=p^a$ let
\[
 S_{\mathcal T}(q)=
 \sum_{(t_e)\in\F_q^m}\prod_\nu\chi_q(D_\nu)
\]
with the labels of Theorem~\ref{tree}. Here $\chi_q(0)=0$.

\begin{theorem}\label{allsums}
If all $x_i^2\ne1$ in $\F_p$, then for every trivalent tree
and all $a\ge1$
\[
 \#C(\F_q)\equiv 1+S_{\mathcal T}(q)+(-1)^{m-1}m\pmod q,\qquad
 \sum_{\lambda\ {\rm in}\ L_G}\lambda^a
       \equiv (-1)^m S_{\mathcal T}(q)-m\pmod q .
\]
In particular these tree sums for all extensions characterize
the whole formal polynomial, including the case of infinite height.
\end{theorem}
\begin{proof}
We first use a path, writing $S$ for its sum. Work throughout
modulo $q$. For prefixes $L_j=M_1Z_1\cdots Z_{j-1}M_j$ with
all joining coordinates in $\F_q^\times$, let $N_j(t)$ count
the prefixes with $X(L_j)=t$. Write $A'_j=(q-1)^{j-1}$ for
their total number and $R_j$ for the total number of zero
entries in these matrices, counted with multiplicity. We claim
\[
 N_{j+1}(t)\equiv
 \sum_u N_j(u)\chi_q(D(u,x_{j+1},t))+A'_j-R_j .
\]
Indeed in Lemma~\ref{addition} a prefix with no zero entry
gives $1+\chi_q(D)$ nonzero solutions. A prefix with a single
zero has $u=\pm1$ and exactly one of the two Laurent
coefficients zero. It gives one solution except at $t=ux_{j+1}$,
hence $\chi_q(D)$ solutions since $D=(t-ux_{j+1})^2$.
A prefix with two zero entries gives $q-1$ at that one value
and zero elsewhere, congruent to $\chi_q(D)-1$.
This proves the transition. The sum over $u$ of the character
is $-1$ modulo $q$ at every $t$ by the monic quadratic sum,
including a double root. To finish on the torus requires
$X(L_{d-1})=x_d$, which gives a unique joining coordinate since
$x_d\ne\pm1$. Starting from $N_1$ supported at $x_1$, we get
the torus count
\[
   N_{d-1}(x_d)\equiv
       S+\sum_{j=1}^{d-2}(-1)^{d-2-j}(A'_j-R_j).
\]

Now take the first joining coordinate outside the torus, say
$Z_j$. Choosing zero or infinity selects a column of $L_j$.
After multiplying by $M_{j+1}$ the matrix is a column times a
row with both entries nonzero. In $R_j$ choices the column
has singleton support, and in $2A'_j-R_j$ choices it has full
support. There are $n=d-1-j$ joining coordinates left. At $n=0$
neither case can give a diagonal matrix.

For $n\ge1$ the number of successful completions modulo $q$
is $1$ for a singleton column and $1+(-1)^n$ for a full column.
Here is the recursion. Starting with a full row, the next
projective joining coordinate followed by the invertible matrix
visits every projective row exactly once. With one step left
this gives one admissible row for a singleton column and none
for a full column. Starting with a singleton row and at least
one step left, one choice gives the zero matrix, with all
subsequent choices free. The other $q$ choices give the same
projective full row. Thus this count is always $1$ modulo $q$.
For a full row and at least two steps the recursion is therefore
$B_n=(q-1)B_{n-1}+2$ modulo $q$, proving both formulae.

Adding the boundary count at each $j\le d-2$ to the corresponding
torus correction cancels $R_j$ exactly, since $n=d-1-j$.
The residual correction is
\[
 \sum_{j=1}^{d-2}(2+(-1)^{d-1-j})A'_j
       \equiv 1+(-1)^{d-2}(d-3).
\]
This proves the first congruence for the path. Scaling all
labels by two turns $4D$ into $Q$, so the four-flag defect
formula of \cite{chain} gives tree independence modulo $q$.
Theorem~\ref{wittfactor} proves the second congruence and
uniqueness.
\end{proof}

In particular the constant $-m$ is forced by the projective
boundary. Already for $m=1$ one recovers $-1-S$ for the
elliptic trace. This extension-field result depends on the
elementary four-flag calculation alone for tree independence.

The independent check \texttt{residual\_test.py} counts all
projective choices by multiplying matrices, including the zero
matrix. It checks 480 instances for four through nine factors
over the prime fields of sizes $3,5,7,11$.

\subsection{From the residual equations to the reciprocal factor}

For every $x_i$ choose $h_i+h_i^{-1}=2x_i$ over the algebraic
closure. The pair is defined over $\F_p$ as an unordered pair.
Let $P_-(T)$ be the local polynomial of \cite{rec} on the smaller
reciprocal summand $V_{\rm sm}(1)$, including its twist.

\begin{theorem}\label{smallslopes}
For every odd prime, every $d\ge4$ and every tuple $x_i\in\F_p$
with $x_i^2\ne1$ and $\prod_i h_i^{\epsilon_i}\ne1$ for every
choice $\epsilon_i=\pm1$, one has
\[
                     P_-(T)_{<1}=L_G(T).
\]
Thus the blocks determine this entire factor to arbitrary
precision, and conversely the factor determines the minimal
formal recurrence. No condition on the reduction of a tree
resolution is needed.
\end{theorem}
\begin{proof}
By the two-torus convolution congruence in
\cite[section on a convolution identity over every odd extension]{rec}
the trace on $V_{\rm sm}(1)$ at $q=p^a$ is congruent modulo $q$
to $(-1)^m S_{\mathcal T}(q)-m$ for the path. That proof uses
only the two finite tori and the compact trace formula, independently
of the present paper. By Theorem~\ref{allsums} this is exactly
the power sum for $L_G$ to the same precision. Eigenvalues of
slope at least one contribute zero modulo $q$. The pole argument
of Theorem~\ref{wittfactor} therefore identifies all the eigenvalues
of slope below one with multiplicity. The assertions on recovery
follow from Corollary~\ref{recover} and the definition of $L_G$.
\end{proof}

\subsection{An independent comparison on a resolution}
The preceding argument identifies the eigenvalues. One can also
see which map carries the slopes on a common open of good reduction.
Let $\mathcal B$ be the parameter space over $\mathbb Z[1/2]$
with ordered $h_i$ invertible, $h_i^2\ne1$, and all the displayed
transversal exclusions. We give a second proof at the $\F_p$-points
of a dense open of this space, under the geometric results in
\cite{chain}. Its extra restrictions pertain only to the comparison
with a smooth projective model.
\begin{proof}[Geometric comparison]
\emph{Step 1. A component with separate roots.}
Work first over the characteristic-zero function field of
$\mathcal B$. Put
\[
 L_j=M_1Z_1\cdots Z_{j-1}M_j,\qquad
 t_j=X(L_j)\quad(1\le j\le d-2),\qquad t_1=x_1 .
\]
Use $t_2,\ldots,t_{d-2}$ as independent parameters. By
Lemma~\ref{addition}, at each step $2\le j\le d-2$ we have
\[
 t_j=t_{j-1}x_j+a_jz_{j-1}+b_j/z_{j-1},\qquad
 u_j=2a_jz_{j-1}+t_{j-1}x_j-t_j,\qquad
 u_j^2=D(t_{j-1},x_j,t_j).
\]
These equations recover $z_{j-1}$ from $u_j$ because
$4a_jb_j=(t_{j-1}^2-1)(x_j^2-1)$ is nonzero on the chosen open.
At the other end put $R'=M_{d-1}Z_{d-1}M_d$. Solve
$X(R')=t_{d-2}$ in exactly the same way, adjoining one more
root of $D(x_{d-1},x_d,t_{d-2})$. The two equations for
$Z_{d-2}$ in $L_{d-2}Z_{d-2}R'$ now have determinant zero.
Both outside matrices have all entries nonzero since their
$X$-values differ from both signs of one. There is precisely
one solution for $z_{d-2}$ and it is a unit.

These constructions and their inverses are regular after
removing the indicated zero loci. Since $4D(u,v,w)=Q(2u,2v,2w)$,
the result is an open of the separate-root chain of \cite{chain}.
Its function field is geometrically integral by square-class
independence there. It gives a generically smooth component of
$C$ of full dimension $m$. No assertion about the remaining
boundary of $C$ is necessary.

\emph{Step 2. Comparing top Witt cohomology.}
Take a smooth projective resolution $P$ of the graph over this
component also resolving the map to a smooth model $Z'$ of the
single-root chain. Write $\rho:P\to C$ for the first map.
The second map $P\to Z'$ is dominant generically finite, given
generically by multiplying the roots. By the result on
intermediate sign quotients of \cite{chain}, $P$ has
$h^0(\mathcal O_P)=h^m(\mathcal O_P)=1$ and all intermediate
structure cohomology zero. We claim
\[
       \rho^*: H^m(C,\mathcal O_C)\longrightarrow
               H^m(P,\mathcal O_P)
       \quad\text{is an isomorphism}.
\]
Both dimensions are one. By proper duality \cite{RD} the dual
map is the trace on global dualizing forms. The intersection
is Gorenstein by the regular sequence argument, which also
applies in characteristic zero. On the common smooth open the
trace restricts to the identity under the identification by
$\rho$. A nonzero top form on $P$ is nonzero there. This proves
the claim without a rational singularities assumption on $C$.

Spread these projective schemes and maps over a smaller open of
$\mathcal B$. By generic flatness, smoothness of the chosen
resolutions after shrinking, and coherent cohomology and base
change, we can keep the ranks and the last isomorphism on all
fibres. On an $\F_p$-fibre the exact sequences for $V$ in
Theorem~\ref{wittfactor} therefore give isomorphisms on
$H^m(W_n\mathcal O)$ by induction and then on rational Witt
cohomology, compatibly with Frobenius. In particular the
slope $<1$ polynomial on $H^m_{\rm cris}(P)[1/p]$ is $L_G$.

\emph{Step 3. Excluding hidden slopes on the resolution.}
On the generic fibre the correspondence of
\cite[Theorem A]{chain} followed by pullback along $P\to Z'$
induces an injection
\[
            V_{\rm sm}(1)\lhook\joinrel\longrightarrow H^m(P).
\]
Indeed pushforward after pullback on $Z'$ is multiplication by
the generic degree. Take the smooth projective product cover
in \cite{rec} for the source. Its product-sign part is identified
with the negative part on the double cover used in
\cite{chain} by the finite quotient and the branch separations
there. These identifications are over the field of definition.
For the normalized pairs inversion lifts by $y_i\mapsto y_i/z_i$.
Together with the deck group it defines the projector on
$V_{\rm sm}$ by averaging. Spread the smooth projective source,
its automorphisms and the correspondence over a further dense
open where the characteristic-zero injection holds. This is
possible by the variation statement of \cite{chain} and
comparison with \'etale cohomology.

An $\F_p$-point in this open lifts to $\mathbb Z_p$ by lifting
its torus coordinates. On the generic fibre of this lift the
displayed injection for $\mathbb Q_p$-\'etale cohomology is
Galois equivariant. Both representations are crystalline by
smooth proper comparison \cite{BMS}. The quotient is crystalline
as well. We use the exact filtered functor $D_{\rm cris}$ and
weak admissibility \cite{CF}. On the two representations the
dimension of $\operatorname{gr}^0$ is one and there are no
negative Hodge indices. For $P$ this follows from Step 2, and
for the source it follows by taking the coefficient of $t$ in
the smaller Hodge polynomial of \cite{rec} before the twist.
Thus the quotient has filtration entirely in degrees at least one.
Its Frobenius slopes are all at least one. Indeed if the slope
$<1$ subspace were nonzero, its Newton number would be strictly
less than its dimension, while its Hodge number in the induced
filtration would be at least its dimension, contrary to weak
admissibility. This argument needs no splitting conjecture for
the correspondence.

Finally the characteristic polynomial on the crystalline source
is $P_-$. To see compatibility with the $\ell$-adic counting
convention, use Katz--Messing \cite{KM} on the smooth projective
product cover. The cohomological degrees are separated by their
weights, so a rational polynomial in Frobenius cuts out the
middle degree in both theories by the Chinese remainder theorem
applied to the degree polynomials. Compose with the finite-group
projector and any power of Frobenius. The alternating trace is
the same intersection with the diagonal in both Weil theories.
Removing the common degree sign compares all power traces, and
the twist divides the $a$th trace by $p^a$ in both. This proves
the identification. Exactness now shows that Step 2 calculated
precisely $P_-(T)_{<1}$.
\end{proof}

\begin{corollary}\label{boundheight}
Under the full hypotheses of Theorem~\ref{smallslopes} and for $m\ge2$, writing $r_-=\dim V_{\rm sm}$,
finite height satisfies $2h\le r_-$. If $m=2$ all the remaining
$r_--2h$ slopes are one. At infinite height in dimension two
all the slopes are one. In particular for five rows the possible
finite heights are bounded by three.
\end{corollary}
\begin{proof}
The perfect pairing on the eigenspace pairs slopes $s$ and $m-s$.
Thus the $h$ slopes below one have $h$ disjoint partners above
$m-1$. Every slope left lies between one and $m-1$. For five
rows $r_-=7$.
\end{proof}

Consequently for $d\ge5$ under these hypotheses, infinite height
can be certified by finitely many blocks. It suffices to have
$W_r(0)\equiv0\bmod p^{2r}$ for every
$1\le r\le\lfloor r_-/2\rfloor$. Indeed any finite height would
give a first failure in precisely this range. For five rows
this requires just the first three blocks.

\section{Consequences and limits}
\paragraph{Information beyond the formal group.}
The exact zeta calculation of \cite[section on exact recovery from
the residual intersection]{rec} sharpens the distinction between
ordinary blocks and enriched data. In its normalized setting with
transversal exclusion, write $Q=p^a$. There is an explicit
polynomial $J_d$ independent of the parameters such that
\[
   \#C(\F_Q)=J_d(Q)+(-1)^{d-3}\tr(F^a\mid V_{\rm sm}(1)).
\]
The proof uses an exact transfer of prefix counts and the full
two-torus identity, independently of our formal group arguments.
For $d=5$ the correction is $1+15Q+Q^2$ and $C$ is a smooth
K3 surface. At seven the five-entry residues $(-3,0,0,0,0)$ and
$(0,0,0,0,0)$ both have infinite height by the three-block test.
Every positive-length aligned block therefore vanishes to the
stated precision in both examples. The two first Frobenius traces
are $21$ and $-35$. The two polynomials are respectively
$(1-7t)^5(1+7t)^2$ and $(1-7t)(1+7t)^6$ by the second trace
calculation there. Thus these congruences cannot determine the
full polynomial in general. The additional projections of
\cite{rec} use nonzero angular weights and arbitrary cutoffs to
recover all slopes.

If $p\nmid a$ the fixed point in Theorem~\ref{all} is the unit root of $u^2-au+ep=0$. Indeed apply the contraction proof to the two-term recurrence and compare $B_{p^r}/B_{p^{r-1}}$ for every $r$. For rational parameters with smooth four-factor reduction, the modularity theorem \cite{bcdt} identifies $a$ with the good Hecke eigenvalue of the weight-two newform of $E$. If $a=0$ and $e=1$ the two-step relation gives
\[
 W_{2j}(k)\equiv(-p^3)^jW_0(k)\pmod {p^{3j+1}},\qquad
 W_{2j+1}(k)\equiv0\pmod {p^{3j+2}}\qquad(j\ge0).
\]
Indeed the base cases are tautology and Theorem~\ref{main} at $r=1$ with $a=0$. Each step gains three powers, and $4j\ge3j+1$ for $j\ge1$. For supersingular reduction at $p\ge5$ the Hasse bound forces $a=0$.

At $p=5$, $x=(3,5,7,9)$, $k=0$, $r=2$ the formal character expression for $a$ gives $-1$ but $x_4=-1$ in $\F_5$. Direct recurrence gives $W_2+5W_1+125W_0\equiv125\pmod{625}$. Here Theorem~\ref{singular} gives $\epsilon=-1$ and
$W_2+5W_1\equiv0\bmod625$. The extra term of the smooth law
accounts for the entire discrepancy. When $a=e=0$ the singular
law gives $p^{2r}\mid W_r(k)$ directly. Nor can a differentiated congruence at a single parameter be inferred from this proof.

\section*{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/XIV/}. The principal entry points are \path{Code/XIV/angular_check.py}, \path{Code/XIV/angular_gpu.py}, \path{Code/XIV/height.py}, \path{Code/XIV/residual_test.py}, \path{Code/XIV/singular_check.py}, \path{Code/XIV/tree_affine.py}, \path{Code/XIV/tree_check.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.

The accompanying \texttt{angular\_gpu.py} uses factorial valuations and unit parts in the finite Legendre expansion. The direct CUDA kernel uses primes from PrimeLabCUDA. The CPU script \texttt{angular\_check.py} uses the three-term recurrence, starting with $2r+v_p((4p^r)!)$ digits and relinquishing $v_p(n)$ digits upon division by $n$. The saved block digest agrees for 796 rows and 3,184 blocks, with $k=0,1,2,3$, and upper prime bounds $503,43,13,7$ at heights one through four. Of these, 2,688 blocks enter the smooth tests. In three factors the fourth argument is exactly $1$. The script \texttt{singular\_check.py} checks the two-term law
on the remaining 496 archived blocks. It also tests 7,056 blocks
from nontrivial lifts of all sorted singular residue quadruples
for $p=3,5,7,11,13$ at height two and 4,800 blocks of lengths
$d=1,\ldots,12$ with at most four residues of square different
from one. The script \texttt{tree\_check.py} tests 3,360 tree
contractions and 180 cases of the unit and nonunit predictions.
The 560 direct affine checks include three quadratic extensions.
The comparisons are separate from the proof. The programme and drafts used AI assistance for derivations, implementation and editing. The authors' verification is pending.
\par\smallskip\noindent\textbf{Open question.}\enspace How few extra weighted blocks suffice to determine
the higher slopes uniformly? The pair at seven rules out
using only aligned blocks. In the normalized case, Section 10
of the reciprocal-period study separates all cohomological
degrees once the full trace data are available.

\end{document}